\documentclass[11pt]{article}
\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\go}[1]{\hyperref[#1]{\ref*{#1}}}
\newcommand{\prooflink}[1]{\hyperref[#1]{proof}}

\newcommand{\eps}{\varepsilon}

\newcommand{\dd}{\,d}
\newcommand{\sech}{\operatorname{sech}}
\title{Equal moduli of continuity and arbitrarily many\\necessary Gaussian measurements}
\author{Eren Ercan\\[-2pt]\small\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{}
\hypersetup{pdftitle={Equal moduli of continuity and arbitrarily many necessary Gaussian measurements}}
\begin{document}
\maketitle
\vspace{-1.3em}
\begin{abstract}
The modulus of continuity determines minimax affine risk for a scalar linear functional in Gaussian white noise. We construct convex experiments with the same modulus at every radius and different unrestricted minimax risks. At every sufficiently small positive strength one experiment needs only one linear measurement. For any $n\ge2$ another needs $n$ and has a unique least favourable prior with exactly $2n$ atoms. Even sequentially chosen directions and independent randomisation cannot lower this measurement count. These examples can be compact semialgebraic sets with an injective observation operator.

In a single compact experiment the number of necessary measurements can tend to infinity while every coefficient of the weak-signal expansion of the risk and of the estimator agrees with the one-measurement solution. The set of small strengths requiring more than one measurement can be any prescribed open set. For semialgebraic examples the first risk difference can occur at any rational order at least sixteen. A small rotation of one measurement recovers this leading term.
\end{abstract}
\begingroup
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section[2]{\vskip1pt\noindent\def\numberline##1{\makebox[1.8em][l]{##1}}\textbf{#1}\nobreak\leaders\hbox to .72em{\hss.\hss}\hfill\nobreak\makebox[1.6em][r]{#2}\par}
\makeatother
\small\tableofcontents
\endgroup
\clearpage\section*{Results}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.245\linewidth}>{\raggedright\arraybackslash}Xl@{}}
\toprule
Hypotheses & Conclusion & Statement and proof\\\midrule
Finite dimension & Equal moduli, different risks and arbitrary measurement counts & \go{th:main}, \prooflink{pr:main}\\[3pt]
Compact experiment & Diverging dimension with identical expansions to all orders & \go{th:flat}, \prooflink{pr:flat}\\[3pt]
Prescribed open set & One measurement suffices precisely off the set near zero & \go{th:open}, \prooflink{pr:open}\\[3pt]
Varying face width & Leading risk difference and limiting least favourable law & \go{th:gap}, \prooflink{pr:gap}\\[3pt]
Finitely many arcs & Unique least favourable prior with two atoms per arc & \go{th:atoms}, \prooflink{pr:atoms}\\[3pt]
Adaptive directions & Strict risk loss below the same finite count & \go{th:seq}, \prooflink{pr:seq}\\[3pt]
One direction & Rotating the measurement recovers the leading term & \go{th:tilt}, \prooflink{pr:tilt}\\
\bottomrule\end{tabularx}\normalsize\medskip
\section{What the modulus determines}
An experiment consists of a compact convex set $K$ of pairs $(x,t)$
in a real separable Hilbert space times $\R$. We observe
$Y(h)=\eps\pair xh+W(h)$, where $W$ is isonormal Gaussian noise, and
estimate the scalar $t$ under squared loss. Write $C$ for the minimax
risk and $k$ for the least dimension of a linear subspace of readings
whose unrestricted minimax risk is $C$. We count a direction once,
regardless of the nonlinear function applied to the readings.
All our sets are centrally symmetric. Their half modulus is
\[
   \omega(r)=\max\{t:(x,t)\in K,\ \norm x\le r\}.
\]
With $Z$ standard normal and $M(d)=e^{-d^2/2}\E\sech(dZ)$, the
best affine risk $Q$ and the strongest two-point Bayes bound $P$ are
\[
 Q=\max_{r\ge0}\frac{\omega(r)^2}{1+\eps^2r^2},\qquad
 P=\max_{r\ge0}\omega(r)^2M(\eps r),\qquad P\le C\le Q .
\]
The first identity belongs to the optimal recovery theory of
Donoho \cite{Donoho}. For the second, reflection makes the equal
prior optimal on a pair and $M$ is its normalised risk. The half
difference of any pair belongs to $K$. We ask what else is fixed
when the entire function $\omega$ is given.

\begin{maintheorem}\label{th:main}
For each $n\ge2$ and rational $\alpha\ge16$ there are two compact
convex semialgebraic experiments with identical moduli at every radius.
For all sufficiently small $\eps>0$ the first has $k=1$ and $C=P$.
The second has $k=n$ and a unique least favourable prior with $2n$
atoms, and its minimax risk satisfies
\[
             C-P\sim L\eps^\alpha,\qquad L>0 .
\]
One may take $n$ observation coordinates, or use $n+1$ coordinates
with the identity observation operator and a coordinate functional
on a convex body.
\end{maintheorem}

\begin{maintheorem}\label{th:flat}
There are two fixed compact convex experiments with identical moduli,
one with $k=1$ for all small positive strengths, the other with
$k\to\infty$ as $\eps\downarrow0$, for which
\[
        \eps^2\log(C-P)\longrightarrow-2
\]
in the second experiment. Their minimax risks and their minimax rules
in every finite $L^p$ of the zero-mean noise law have identical
asymptotic expansions to all orders. The target can be a coordinate
of the observed mean before scaling by $\eps$.
\end{maintheorem}

\begin{maintheorem}\label{th:open}
Fix $n\ge2$ and any open $O\subset(0,1)$. One can keep the same modulus
independently of $O$ and obtain $k=n$ and $C>P$ on $O$, with $k=1$
and $C=P$ off $O$, throughout a sufficiently small positive interval.
The generating curves can be smooth. Only open sets occur as
$\{C>P\}$ on an open interval for a compact experiment.
\end{maintheorem}

The distinction in Theorem~\ref{th:flat} survives knowledge of every
formal Hermite coefficient. In Theorem~\ref{th:open}, already two
signal coordinates allow any open set of failure near zero. With one
coordinate the exceptional set has finite logarithmic measure, and
with semialgebraic constraints it has finitely many components in any
finite dimension \cite{Recovery}.

\section{A family with one modulus}
Write the signal before an optional extra reading as $x=(x_1,x_V)$
in $\R\oplus V$, where $V=\R^m$ with $m=n-1$ or $V=\ell^2$. Use the
standard basis $e_i$ and put
\[
 v_i=e_i/i\ (i\ge1),\qquad
 v_0=-\sum_{i\ge1}2^{-i}v_i,\qquad
 b=\frac{\sum_{i\ge1}2^{-i}e_i}{\norm{\sum_{i\ge1}2^{-i}e_i}} .
\]
In finite dimensions truncate both sums at $m$. Let $J$ consist of
these vertices and in infinite dimensions also their limit $0$.
Let $\pi$ put mass proportional to $1,2^{-1},2^{-2},\ldots$ on the
listed vertices starting at $v_0$, and no mass on the limit. Put
\[
 z(v)=\pair bv,\qquad M_2=\int z(v)^2\dd\pi(v)>0,\qquad
 D_J=\overline{\operatorname{conv}}J .
\]
Thus $\int v\dd\pi=0$, and the $z$ values on $J$ are distinct.
The closed hull is compact since finite nets approximate it by
finite-dimensional polytopes.

Let $0\le u\le U=1/8$, and choose a nonnegative Lipschitz function
$r(u)\le u$ with $r(0)=0$. We use the functions below.
\begin{align*}
 X&=(1-u)/(1+u^2/2),& p&=X(1,ub/2),& a&=1-u^2(1+uX/2)/2,\\
 N&=(u,u^2 b/2),& c(u)&=1-u+u^2/2,& Q_uv&=(-u z(v),v).
\end{align*}
Take the closed convex hull of the arcs
\begin{equation}\label{eq:arc}
 x(u,v)=p+r(u) Q_uv,\qquad
 t(u,v)=a-u^2r(u)z(v)/2,\qquad v\in J,
\end{equation}
the point $(0,c(U))$, and their negatives. For the comparator
use $r\equiv0$. Either keep the signal $x$ or add a coordinate
$\kappa t$ to get $\widetilde x=(x,\kappa t)$ with $\kappa=1$.
We use $\kappa=0$ to denote the former choice, suppressing its
zero coordinate. The same $\kappa$ is always used in both experiments.

\begin{lemma}\label{lm:mod}
The half modulus is independent of $r$ and of the vertices. For
$\kappa=0$ its graph joins $(0,c(U))$ linearly to
$(\norm{p(U)},a(U))$, follows $(\norm{p(u)},a(u))$ back to $u=0$,
and then stays at one. For $\kappa=1$ the least radius for each
nonnegative target $t$ changes from $R$ to $\sqrt{R^2+t^2}$.
\end{lemma}
\begin{proof}
At parameter $s$ the arc identities
$1-x_1=s(1+\pair b{x_V})$ and $t=1-s^2(1+\pair b{x_V})/2$
give the supporting inequality with its slack,
\begin{equation}\label{eq:slack}
 c(u)-[t(s,v)-\pair{N(u)}{x(s,v)}]
     =(1+\pair b{x_V(s,v)})(u-s)^2/2 .
\end{equation}
The factor in parentheses is bounded away from zero. The remaining
generators satisfy the inequality since $c$ decreases and all positive
arcs have $t-\pair N x>0$. The centre $(p,a)$ belongs to the hull by
averaging with $\pi$. As $N=(u/X)p$, every signal of norm at most
$\norm p$ has target at most $a$. The norm
$X\sqrt{1+u^2/4}$ decreases strictly, and the same support at $U$
gives the initial segment by interpolation. The assertion about the
extra coordinate follows by minimising the squared signal norm at
fixed target.
\end{proof}

\begin{figure}[!t]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[xshift=2.8cm,yshift=1.9cm]
\draw[->,Ink] (-2.4,-.4)--(2.5,-.4) node[right] {$x_1$};
\draw[->,Ink] (-2.25,-1.53)--(-2.25,2.25) node[above] {$x_V$};
\draw[Teal,->,very thick] (-2.25,-.4)--(.65,.325);
\draw[Teal,densely dotted] (.65,.325)--(2.15,.7);
\draw[Rust,dashed,thick] (.225,2.025)--(1.075,-1.375);
\draw[Blue,thick] (-.2,2.025)--(1.075,-.525);
\fill[Blue] (-.2,2.025) circle (2pt) node[left] {$v_1$};
\fill[Blue] (1.075,-.525) circle (2pt) node[below right] {$v_0$};
\fill[Teal] (.65,.325) circle (2.2pt) node[above right=2pt] {$p$};
\node[Ink] at (0,-2.05) {A face at fixed slope};
\end{scope}
\begin{scope}[xshift=8.45cm,yshift=.68cm]
\draw[Ink,->] (0,0)--(5.3,0) node[right] {$\norm x$};
\draw[Ink,->] (0,0)--(0,3.3) node[above] {$t$};
\draw[Teal,very thick] (0,.63)--(1.5,1.95) -- plot[domain=1.5:4.2,samples=50] (\x,{1.95+.88*(\x-1.5)-.88*(\x-1.5)^2/5.4}) --(5,3.138);
\draw[Blue,dashed] (1,1.94022)--(4.1,3.45578);
\fill[Teal] (2.7,2.77133) circle (1.9pt);
\node[below right] at (2.38,2.6) {$(\norm p,a)$};
\node[left] at (0,.63) {$c(U)$};
\node[Ink] at (2.6,-.83) {The common half modulus};
\end{scope}
\end{tikzpicture}
\caption{The projected face in blue crosses the line perpendicular to $p$ in red. Changing its width preserves the support at the centre and the entire modulus. The displacement along the green direction is small but nonzero. Its square enters the first difference of minimax risks. The geometry is schematic.}
\end{figure}

\subsection*{The two-point rule}
Write $\rho=-M'/(2M)$. Set $P_0=(p,\kappa a)$,
$D=\norm{P_0}$, $D_0=\sqrt{1+\kappa^2}$, $e=P_0/D$, $d=\eps D$.
At small $\eps$ choose $u$ by
\begin{equation}\label{eq:contact}
    w=a\eps\rho(d)/D,\qquad u/X=w/(1-\kappa^2 w).
\end{equation}
Since $\rho(d)=d+O(d^3)$ is smooth and odd, the implicit function
theorem gives $u=\eps^2+O(\eps^4)$ with $u'(\eps)\sim2\eps$.
The supporting normal for maximising $\log t+\tfrac12\log M(\eps\norm{\widetilde x})$
at $(P_0,a)$ is proportional to that of $t-\pair N x$ by
\eqref{eq:contact}. The objective is concave for small strengths
since $-\tfrac12\log M$ is increasing and convex near zero.
Thus $P=a^2M(d)$, independently of $r$, and the common pair rule is
\[
            f=a\tanh(dY(e)).
\]
For $r>0$ on the contact face two different vertices have different
score means. This is possible because the supporting functional uses
both the signal and the target.

\section{The first difference in risk}
In what follows $r$ without argument means $r(u(\eps))$. Set
$W_\eps=\eps^{12}r^2$. All estimates below hold along arbitrary
sequences on which $r>0$, including sequences on which $r$ is smaller
than any power of $\eps$.

\begin{maintheorem}\label{th:gap}
If $r=0$, then $C=P$ for all sufficiently small strengths with that
property. Along $r>0$,
\begin{equation}\label{eq:gap}
 C-P=\big(D_0^4 M_2/2+o(1)\big) W_\eps .
\end{equation}
Under every least favourable prior, reflect parameters of negative
target to the positive side, writing $(x,t)$ for the reflected pair.
Then $(x_V-p_V)/r$ converges in distribution to $\pi$ in norm topology.
The minimax rule $f_*$ satisfies
$\norm{f_*-f}_{L^2(\mathrm{noise})}=o(\sqrt{W_\eps})$.
\end{maintheorem}

\begin{proof}\phantomsection\label{pr:gap}
For a reflected point put
\[
 \gamma=(1-\kappa^2 w)(c(u)-t+\pair N x),\qquad
 h=\pair e{\widetilde x-P_0}.
\]
The target obeys $t=a+a\rho(d)\eps h-\gamma$.
There is $v\in D_J$ such that
\begin{equation}\label{eq:approx}
 (x,t)=(x(u,v),t(u,v))+O(\sqrt\gamma),\quad
 h=-\frac{Xu+\kappa^2a u^2}{2D}\,r z(v)+O(\sqrt\gamma).
\end{equation}
Indeed \eqref{eq:slack} bounds the average squared distance of the arc
parameters from $u$ by a constant times $\gamma$. The other generators
have slack bounded below for small $u$ and hence total weight
$O(\gamma)$. Use the uniform Lipschitz bound on the arcs, fill the
remaining weight with $v=0$ and pass to the closed hull. We may take
$v$ measurably by projecting $(x_V-p_V)/r$ onto $D_J$ for $r>0$,
since the resulting change times $r$ is $O(\sqrt\gamma)$.

Write $R_f$ for frequentist risk. In coordinates
$s=d+\eps h$, $q=t/a$ it is $a^2 R_d(s,q)$ with
$R_d(s,q)=\E(\tanh(d(Z+s))-q)^2$. At the positive endpoint
$(d,1)$ the gradient is $2M(-\rho,1)$ and the Hessian has entries
$2d^2H,-2dM,2$ where $H=\E\sech^4(d(Z+d))$ and $\rho=dH/M$.
Indeed under the symmetric mixture, putting $T=\tanh(dY(e))$,
the positive density ratio is $1+T$. Differentiation and symmetry
give these formulas and Gaussian integration by parts gives $M'=-2dH$.
Along the tangent,
\[
 R_d(d+y,1+\rho y)-M(d)=\beta(d)y^2+O(d^3|y|^3),\qquad
 \beta=d^2 H(H-M^2)/M^2\sim2d^6 .
\]
Here $H-M^2$ is the variance of $\sech^2(d(Z+d))$, asymptotic to
$2d^4$. The remainder follows by differentiating three times.
Lowering the tangent target to $t\ge0$ costs at least a fixed
multiple of $\gamma$ in risk since the tangent target tends to one
and the mean of $f$ tends uniformly to zero. It follows that for
some constant $c_1>0$,
\begin{equation}\label{eq:risk}
 R_f-P\le W_\eps\big(D_0^4 z(v)^2/2+o(1)\big)-c_1\gamma .
\end{equation}
To see the uniformity, the leading term before substitution is
$(2D_0^6+o(1))\eps^8 h^2$ and the remainder is $O(\eps^6|h|^3)$.
In \eqref{eq:approx} the face term is $O(\eps^2r)$, so its cubed
contribution is $O(W_\eps r)$. The terms involving $\sqrt\gamma$
are absorbed by $o(W_\eps)+o(\gamma)$ using the quadratic inequality
for products. Equality to $o(W_\eps)$ holds at all face points.
For $r=0$ the same bounds give $R_f-P\le-c_1\gamma$.

\subsection*{A prior with a negligible posterior adjustment}
Choose $v$ with law $\pi$ on the contact face and give the two signs
equal probability independently. The average risk of $f$ has the
claimed leading term. We show the posterior adjustment has smaller
squared norm. Put
$\Delta=\eps(\widetilde x(u,v)-P_0)$, $m=\pair e\Delta$,
$Y_\Delta=Y(\Delta)$. Relative to the symmetric binary observation
mixture, the signed density for target minus $f$, averaged over the
two signs for this $v$ and divided by $a$, equals
\[
 e^{-dm-\norm\Delta^2/2}
 \left[(1-T^2)\sinh Y_\Delta+
 \rho m(T\cosh Y_\Delta+\sinh Y_\Delta)\right].
\]
This follows by factoring the two translated likelihoods separately.
The terms $(1-T^2)Y_\Delta+\rho mT$ vanish after averaging in $v$.
Since $\norm\Delta=O(\eps r)$, $m=O(\eps^3 r)$, the remaining
$L^2$ norm under the binary mixture is
\[
 O((\eps r)^3+\eps^5 r^2)=o(\eps^6r)
\]
by Gaussian exponential moments and $r=O(\eps^2)$. For each sign
Jensen's inequality bounds the averaged likelihood ratio below by
$\exp(-\int\norm\Delta^2\dd\pi/2)$ using $\int\Delta\dd\pi=0$.
Consequently division by the observation density to obtain the
posterior costs only a bounded factor in squared loss. This proves
the lower bound in \eqref{eq:gap}.

\subsection*{Why every vertex occurs}
Least favourable priors exist. For clarity, bounded rules have
continuous risks by Gaussian translation, and Bayes risk is an
infimum of their integrals. It attains its maximum on the compact
space of priors. Differentiating along addition of a point mass
gives the pointwise risk of the posterior minus its average, by
sandwiching with the old and new posteriors and bounded convergence.
Hence that posterior is minimax. Equivalence of Gaussian shifts
and squared loss give uniqueness, so $f_*$ is odd up to null sets.

Under any least favourable prior, orthogonal projection gives
\[
 C+\E(f_*-f)^2=\E R_f .
\]
Thus \eqref{eq:risk} implies $\E\gamma=O(W_\eps)$ and
$\norm{f_*-f}_2=O(\sqrt{W_\eps})$ under its observation mixture.
For any fixed $b'\in V$ take $L=(-u\pair b{b'}/2,b',0)$ orthogonal
to $e$. Test the posterior residual against $Y(L)$. Its second moment
is bounded for fixed $b'$, so
\[
 \E[(t_{\rm orig}-f)Y(L)]=O(\eps^6r).
\]
Here $t_{\rm orig}$ denotes the signed target. Conditional independence
of $Y(L)$ and $Y(e)$ at fixed parameter cancels the two signs, leaving
$\eps\E[(t-\E_{\widetilde x} f)\pair L{\widetilde x-P_0}]$ with
reflected points. Divide by $\eps r$. By \eqref{eq:approx} the error
from $\sqrt\gamma/r$ tends to zero in $L^2$, $t\to1$ in probability,
$\E_{\widetilde x}f=o(1)$ uniformly and
$\pair{L}{(Q_uv,0)}=\pair{b'}v+O(u^2)$. Hence every limit law of
$v$ on the compact set $D_J$ has mean zero.

For a mean-zero law on $D_J$, $\E z^2\le M_2$, with equality only
for $\pi$. Indeed lift each point to a probability on $J$ with that
barycentre, using measurable selection on compact spaces. Equivalently
one can lift finite approximations and take weak limits of the joint
laws, preserving the conditional barycentre by continuous tests.
The average lifted law has mean zero, so each coordinate forces the
mass at $v_i$ to be $2^{-i}$ times the mass at $v_0$. In the infinite
case the remaining mass may be at zero. Jensen's inequality for
$z^2$ proves the bound. Equality forces all mass onto the listed
vertices and each conditional law to be a point mass because the
$z$ values are distinct.

The lower bound and \eqref{eq:risk} now force equality for every
limit law and $\E(f_*-f)^2=o(W_\eps)$. For a symmetric least favourable
prior, obtained by reflection and averaging, its observation density
relative to noise is bounded below by a positive constant by Jensen's
inequality. This proves the asserted noise norm estimate.
\end{proof}

\section{The number and location of the atoms}
For this section $V=\R^{n-1}$, $n\ge2$. Assume also that $r$ is twice
continuously differentiable on $(0,U]$ with $u|r''(u)|$ bounded.
These conditions allow all the widths used below.

\begin{maintheorem}\label{th:atoms}
At every sufficiently small positive strength with $r>0$ the set of
maximum risk of $f_*$ consists of $n$ opposite pairs, one positive
point on each arc. Its arc parameters are
$u_i=u+o(\eps^6r)$. The unique least favourable prior charges all $2n$
points, with masses tending to $\pi(v_i)/2$ at either sign. The least
dimension of a minimax linear observation is $n$.
\end{maintheorem}

\begin{proof}\phantomsection\label{pr:atoms}
We localise every maximiser, including any that a chosen prior might
miss. Denote the risk difference $R_{f_*}-R_f$ by $E$, viewed as a
function of the free coordinates $(\widetilde x,t)$. Uniformly on
bounded sets, for $0\le j\le2$,
\begin{equation}\label{eq:der}
 \norm{\partial_{\widetilde x}^j E}
 +\norm{\partial_{\widetilde x}^j\partial_t E}
       =o(\eps^{6+j}r),\qquad \partial_t^2 E=0 .
\end{equation}
Indeed differentiate the Gaussian density against
$(f_*-f)(f_*+f-2t)$ and use Theorem~\ref{th:gap} and Cauchy--Schwarz.
Every signal derivative gives a factor $\eps$. For the pullback to
$(x,t)$ the target derivative includes the extra reading when present.

Consider a reflected maximum point. From \eqref{eq:risk} and
\eqref{eq:der}, $\gamma=o(\eps^6r)$. A sharper estimate follows by
comparing with $(P_0,a)$, where $R_f=P$. By \eqref{eq:approx},
$\norm{\widetilde x-P_0}=O(r+\sqrt\gamma)$ and
$|t-a|\le K\eps^2(r+\sqrt\gamma)+\gamma$ for a fixed $K$.
Apply \eqref{eq:der} to the difference of $E$ at these points. Then
\[
 c_1\gamma\le O(W_\eps)+o(\eps^7r)(r+\sqrt\gamma)
                    +o(\eps^6r)\gamma ,
 \qquad \gamma=o(\eps^7r^2).
\]
In particular $h=O(\eps^2r)$ and $t-a=O(\eps^4r)$.
The target derivative of the pulled back risk tends to two.
The first variation at the maximum thus exposes a face of $K$
for a functional $t-\pair{N'}x$ with
\begin{equation}\label{eq:normal}
                  \norm{N'-N}=o(\eps^6r).
\end{equation}
In detail, the ratio of the negative signal gradient to the target
derivative for $R_f$ equals $N$ at the centre of the face by
\eqref{eq:contact}. At the maximum its change is
$O(\eps^4 |h|+\eps^2|t-a|)$, which alone gives $O(\eps^6r)$.
For the stronger estimate, the derivative of $-R_s/R_q$ along
$(1,\rho)$ at $(d,1)$ is $-\beta/M$ by the tangent Hessian.
Its second derivatives stay bounded near this point. The change
of ratio in the physical coordinates is therefore
\[
 O\big(\eps(\beta\eps |h|+\eps^2 h^2+\gamma)\big)
       =o(\eps^6r).
\]
The additional coordinate replaces a scalar slope $b'$ by
$b'/(1-\kappa b'e_{\rm last})$ times the first coordinates of $e$,
a uniformly smooth operation here. Equation \eqref{eq:der} changes
the normal by $o(\eps^7r)$.

A generator maximising this new functional has parameter
$s=u+o(\eps^6r)$ by comparison with its own arc at $u$, using
\eqref{eq:slack}, \eqref{eq:normal} and the Lipschitz bound.
Distant generators are excluded by their fixed slack. On the small
interval about $u$ the unperturbed functional has second derivative
bounded above by a negative constant, by differentiating
\eqref{eq:slack} and using $|r''(s)|=O(1/u)$ there.
The perturbation of that derivative is $o(\eps^6r/u)$.
Hence each arc contributes at most one point to this face.

\subsection*{A maximum cannot lie between two of the arcs}
If the maximum is a convex combination with positive coefficients
at two distinct generators, their difference is a feasible two-sided
direction at the maximum. Denote the increments by $\delta\widetilde x$,
$\delta t$, $\delta s=\eps\pair e{\delta\widetilde x}$ and
$\delta q=\delta t/a$. From \eqref{eq:approx} on the face at $u$
and the displacements just proved,
\[
 \norm{\delta\widetilde x}=O(r),\qquad
 \delta s\sim-\eps^3 r\,(z(v_i)-z(v_j))/(2D_0),\qquad
 |\delta t|=O(\eps^4r).
\]
By tangency to $R_{f_*}$ the ratio $\delta q/\delta s$ differs
from $-R_s/R_q$ at the maximum by $o(\eps^4 r)$ using
\eqref{eq:der}. The preceding ratio estimate therefore gives
$\delta q/\delta s=\rho+o(\eps^3)$. The second directional derivative
of $R_f$ is
\[
       2a^2(\delta s)^2\big(\beta(d)+o(\eps^6)\big).
\]
Indeed at the contact the linear error in the slope has coefficient
$2(\rho-dM)=O(d^3)$ in the half Hessian. Moving the evaluation
point changes that half Hessian on directions $(1,O(d))$ by
$O(d^3\eps|h|+d^2|q-1|)=o(\eps^6)$.
\subsection*{The cancellation in the second derivative}
The direct bound in \eqref{eq:der} would give $o(\eps^8r^3)$.
For $r$ as large as $\eps^2$ this leaves two powers of $\eps$ to
recover. Let $g=f_*-f$, $l=\delta\widetilde x/r$ and write
$L_x$ for the likelihood of the signal $\widetilde x$ relative to
noise. The term of the second derivative that is linear in $g$
and has two signal derivatives is
\[
 2\eps^2r^2\E_0 g(f-t)L_x
 \left[(Y(l)-\eps\pair l{\widetilde x})^2-\norm l^2\right].
\]
Only the odd part of the factor multiplying $g$ contributes. At the
binary contact $(f-a)L_{P_0}$ is even, since
$(\tanh z-1)e^z=-\sech z$. At our point $(f-t)L_x$ differs from it
in noise $L^4$ by $O(\eps r+\eps^4r)$, by the Gaussian likelihood
derivative. Also $\pair l{\widetilde x}=O(\eps^2+r)$ by the estimate
on $\delta s$. Thus the odd part has $L^2$ norm $O(\eps^3)$.
The displayed term is $o(\eps^{11}r^3)=o(W_\eps)$.
For the quadratic term use
$\norm{g^2}_{4/3}\le C\norm{g}_2^{3/2}$ by boundedness, where
$\norm{g}_2=o(\eps^6r)$. The likelihood times the polynomial has
bounded fourth moment. After multiplication by $\eps^2r^2$ this
gives $o(W_\eps)$ since $r\le O(\eps^2)$. The mixed target term is
$o(\eps^7r)\,O(r)\,O(\eps^4r)=o(W_\eps)$ by \eqref{eq:der}.
The total second derivative is therefore strictly positive, a
contradiction to maximality.

Each maximum is now a single generator. On each arc in the indicated
neighbourhood its risk has second derivative tending to $-2$.
Indeed $t'=O(u)$ and $t''=-1+O(u)$ there. The risk of $f$ has signal
gradient $O(\eps^2)$, whose product with $x''$ needs care when
$r''=O(1/u)$. That gradient is parallel to $p$ in the original signal
coordinates and $\pair p{Q_s v}=O(u)$ for $s$ near $u$.
Thus even the term containing $r''$ is $O(\eps^2)$.
The remaining signal and mixed derivatives vanish in the limit,
and \eqref{eq:der} bounds the differentiated error including its
product with $x''$. This proves uniqueness on each positive arc.

\subsection*{The weights and the dimension}
A symmetric least favourable prior must use all arcs at small strengths
by Theorem~\ref{th:gap}. In fact the linear map
\begin{equation}\label{eq:scale}
       x\longmapsto (x_1/X,\ (x_V-u b x_1/2)/r)
\end{equation}
takes the positive maximum on arc $i$ to $(1,v_i)+o(1)$.
These $n$ vectors are linearly independent by the simplex construction.
Hence the positive signals are independent even if the extra reading
is present.

For uniqueness compare the posterior ratios for two weight vectors
$\lambda,\mu$ on the signed points. After clearing denominators the
coefficient for each unordered nonopposite pair $i,j$ is a positive
factor times
\[
        (\lambda_i\mu_j-\lambda_j\mu_i)(t_i-t_j)
\]
at the exponential with signal sum $\widetilde x_i+\widetilde x_j$.
All these sums are distinct by independence, so each coefficient
vanishes by linear independence of exponentials. Same-sign targets
are distinct since their positive differences up to orientation are
$-u^2r(z(v_i)-z(v_j))/2+o(u^2r)$ by the arc displacements.
Opposite signs have different targets. The graph of nonopposite
pairs is connected for $n\ge2$. Comparing to the strictly positive
symmetric weights therefore gives equality of the vectors.

Finally a subspace retaining the minimax risk admits a least favourable
prior on one fibre of its orthogonal complement \cite[Theorem D]{Recovery}.
For clarity, the full posterior must then depend only on the subspace.
At each retained observation the signed residual measure on discarded
means therefore has zero Gaussian convolution. Injectivity on every
finite coordinate projection makes this measure zero. Conditioning
on the discarded mean thus preserves the posterior and almost surely
the Bayes value, since its average is maximal. Conversely the posterior
of a prior on one fibre uses only the retained subspace. The minimum
dimension is consequently the smallest affine dimension of a least
favourable signal support. Here the unique support has affine dimension
$n$, as required.
\end{proof}

\subsection*{Sequential measurements}
The lower bound survives a change in the observation protocol.
At each step the experimenter may choose the next direction as
a measurable function of all previous readings and independent
randomness. Each reading is taken from the same Gaussian observation.

\begin{maintheorem}\label{th:seq}
In Theorem~\ref{th:atoms}, at each sufficiently small strength
with $r>0$, the infimum of the worst risk over all such protocols
using at most $n-1$ readings is strictly larger than $C$.
Any protocol attaining $C$ has to observe a span containing all
$n$ positive maximum signals almost surely.
\end{maintheorem}
\begin{proof}\phantomsection\label{pr:seq}
Use the least favourable prior. Write its scaled signals as
$\mu_i=\eps\widetilde x_i$, with both signs indexed, and let
$c_i>0$ be the mass times $\exp(-\norm{\mu_i}^2/2)$.
The full posterior is
\[
       g(y)=\frac{\sum_i c_i t_i\exp\pair{\mu_i}y}
                     {\sum_i c_i\exp\pair{\mu_i}y}.
\]
Let $S$ be the span of the signals. For almost every $y$ every
line of constancy of $g$ through $y$ has direction in $S^\perp$.
Indeed for any other direction the maximising indices $I$ for
the directional inner products form a nonempty proper subset.
Taking the limit along the line gives $g(y)=g_I(y)$, where
$g_I$ retains just those indices. For each such subset this is
a nontrivial analytic equation. To see this, $I$ contains no
opposite pair, by symmetry and positivity of the maximum. There
is a nonopposite pair crossing its boundary since the graph
of these pairs is connected. Its exponential in the cross
product has a unique sum of signals and a nonzero coefficient,
as in the uniqueness proof. There are only finitely many subsets.

Let $V$ be the final span. Conditional on the transcript, including
the random seed, the observation has the prior mixture conditioned
on its projection onto $V$, with $V$ now held fixed. Indeed remove
redundant directions and orthogonalise each new direction against
its predecessors. Given the signal, each step reads one fresh
normal coordinate, leaving independent standard noise on the
remaining complement. The product likelihood updates the weights
using just the projected means. This proves the assertion by
induction, also at a stopping step.

For a deterministic subspace $V$ let $b(y,V)$ be the variance
of $g$ under this conditional mixture on $y+V^\perp$. It is
continuous in $y$ and the orthogonal projector onto $V$: the
weights are positive continuous functions of the projections
and one can project a common independent Gaussian for the
remaining noise. The conditional density on the fibre is positive
everywhere. Thus for almost every $y$, simultaneously for all
$V$ missing any part of $S$, we have $b(y,V)>0$. The minimum
over subspaces of dimension below $n$ is then positive by
compactness, since $\dim S=n$. Its expectation under the full
mixture is a strictly positive lower bound on the excess Bayes
risk by conditional variance. For equality with unrestricted risk
the same identity forces $S\subseteq V$ almost surely. All the
shifted laws are equivalent, giving the conclusion for every
parameter.
\end{proof}

\section{Prescribing the risk difference}
\begin{proof}[Proof of Theorem~\ref{th:main}]\phantomsection\label{pr:main}
Take $r(u)=u^{(\alpha-12)/4}$. All arcs and their convex hull are
semialgebraic by rationality and Carathéodory's theorem. By
\eqref{eq:gap}, $L=D_0^4 M_2/2$. Theorem~\ref{th:atoms} gives the
atom and dimension statements. For the comparator $f$ is minimax by
Theorem~\ref{th:gap} and is nonconstant. To ensure both bodies have
interior in the identity observation formulation, include also the
points with $x=\pm e_i/8$ in the transverse coordinates, $x_1=t=0$.
They have fixed positive slack in \eqref{eq:slack} and preserve the
modulus and all estimates. Together with the pure target and the
endpoint at $u=0$ they span the ambient space.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:flat}]\phantomsection\label{pr:flat}
Use $V=\ell^2$ and $r(u)=\exp(-1/u)$ extended by zero.
Theorem~\ref{th:gap} gives the logarithmic limit. Under any sequence
of least favourable priors the reflected transformed signals
\eqref{eq:scale} converge in law to $(1,v)$ with $v\sim\pi$ by
\eqref{eq:approx} and $\E\gamma=O(W_\eps)$. For any fixed $N$,
neighbourhoods of $(1,v_1),\ldots,(1,v_N)$ are eventually all hit.
They can be chosen so that any selection is linearly independent,
as are arbitrary sign changes of that selection. Thus the affine
dimension of the unreflected support is at least $N-1$. The fibre
argument in the previous proof applies also in separable Hilbert
space. As $N$ was arbitrary, $k\to\infty$.

The common binary rule and risk have expansions to all orders since
$u(\eps)$ is smooth at zero and all derivatives of the rule of fixed
order are bounded by polynomials in finitely many Gaussian coordinates
near zero. Theorem~\ref{th:gap}, boundedness and interpolation give
the same expansions for the second experiment in every finite $L^p$.
In particular pairing either estimator with any fixed Hermite
polynomial gives the same coefficients to every order.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:open}]\phantomsection\label{pr:open}
On a small interval the map $\eps\mapsto u(\eps)$ in
\eqref{eq:contact} is strictly increasing and independent of $r$.
Take a smooth nonnegative $r$ positive precisely on the image of the
prescribed open set in that interval. For example on each component
$(a_0,b_0)$ use
\[
   r(u)=u\exp\big(-1/(u-a_0)-1/(b_0-u)\big)
\]
and set it to zero elsewhere. All derivatives tend to zero at boundary
points by exponential decay, also along shrinking components.
Theorems~\ref{th:gap} and \ref{th:atoms} apply uniformly in the sense
of limits along arbitrary sequences with $r>0$. On the zero set the
nonconstant binary rule is minimax. Finally the risks of bounded
rules vary uniformly continuously with strength by the Gaussian
translation bound on a bounded signal set. Infima, suprema and
the binary value preserve continuity, so strict failure is open.
\end{proof}

\section{How close can one measurement come?}
Let $C_1$ be the infimum of the worst risk over all choices of one
unit direction and all functions of that reading.

\begin{maintheorem}\label{th:tilt}
For the experiments of Theorem~\ref{th:gap}, along $r>0$ one has
\[
               C_1-C=o(W_\eps).
\]
In finite dimensions under Theorem~\ref{th:atoms} the left side is
strictly positive at every sufficiently small such strength.
The same strict inequality holds in Theorem~\ref{th:flat}.
\end{maintheorem}

\begin{proof}\phantomsection\label{pr:tilt}
In finite dimensions choose $b'$ by
$\pair{b'}{v_i}=z(v_i)^2-M_2$ for $1\le i\le m$. The same equality
holds at $v_0$ by taking the $\pi$ average. Thus convexity gives
\[
      z(v)^2-\pair{b'}v\le M_2\qquad(v\in D_J).
\]
Set $L=(-u\pair b{b'}/2,b',0)$ as in the proof of
Theorem~\ref{th:gap}. Rotate the argument of the binary rule by using
\[
   f_\eta=a\tanh\big(dY(e)+(\eta/a)Y(L)\big),\qquad
   \eta=D_0^4\eps^{11}r/4 .
\]
This uses one linear measurement. The second derivative of the risk
in $\eta$ is uniformly bounded by a constant times the second moment
of $Y(L)$. At zero the first derivative at a reflected parameter is
\[
  2\eps\pair L{\widetilde x-P_0}\,
      \E_{\widetilde x}\big[(f-t)(1-f^2/a^2)\big],
\]
by orthogonality. The last expectation is $-1+O(\eps^2+\gamma)$
since $t=a+a\rho\eps h-\gamma$, $a=1+O(\eps^4)$ and
$\E_{\widetilde x}f=O(\eps^2)$. By \eqref{eq:approx} the scalar
product equals $r(\pair{b'}v+O(u^2))+O(\sqrt\gamma)$.
The error containing $\eta\eps\sqrt\gamma$ is absorbed by
$o(W_\eps)+o(\gamma)$ and $\eta^2=o(W_\eps)$. Adding the first
variation to \eqref{eq:risk} now gives the bound in
\eqref{eq:gap} uniformly from above.

In infinite dimensions truncate the prescription for $b'$ at $N$
and put its remaining coordinates equal to zero. For large $N$ the
tail vertices have $z(v_i)^2<M_2$. The inequality at $v_0$ loses at
most $M_2\sum_{i>N}2^{-i}$ by the barycentre identity. First take
the upper limit for fixed $N$, then let $N\to\infty$.

Finally the best one-dimensional risk is attained. In the weakly
compact unit ball of directions, weak convergence implies uniform
convergence of the scalar means on the compact signal set. The
bounded-loss Gaussian translation bound gives continuity of the
optimal scalar risk with noise variance fixed at one. Any direction
of norm below one describes a degraded experiment obtainable from
a unit reading by adding independent noise, or a constant experiment
at norm zero. Averaging over this extra noise cannot increase squared
risk. The dimension conclusions therefore force strict inequality.
\end{proof}

\begin{question}
Can a fixed ellipsoid in a separable Hilbert space require arbitrarily
many linear measurements as the signal strength increases? For small
strengths the sharp uniform radius in \cite{Recovery} forces a single
measurement. The constructions here achieve unbounded dimension at
the other end of the strength range by varying the width of exposed
faces.
\end{question}

\par\medskip\noindent\textbf{Companion proofs.}
The source archive includes the cited arguments in \texttt{anc/proofs}.
The file names use the bibliography key \texttt{Recovery}.

\end{document}